\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,geometry,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue}
\newcommand{\wsat}{\operatorname{wsat}}
\newcommand{\grid}{\mathbin{\square}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{Tree seeds for every proper even cycle of length at least eight\\
in rectangular grids\\\large Version 1}
\author{Robert Barritz\\\small Prepared with substantive AI assistance}
\date{19 October 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a weakly $C_L$-saturated spanning
tree in $P_a\grid P_b$ for all $a,b\ge3$ and even $8\le L<ab$.
Consequently the weak saturation number is $ab-1$.
The core reduction covers every nonsquare and leaves one critical
target in each sufficiently large square. The remaining even-square
construction keeps a remote bottom edge in every witness on six rows;
a two-row graft transports that edge and raises the target by twice the
width. An odd-height anchored construction covers the odd squares.
The proof also uses deficit-band constructions and a direct protected-edge
cycle construction. Expanded coordinate dependencies and exact
small base certificates accompany this manuscript.

\end{abstract}

\section{Statement, conventions and mechanism}
The path $P_a$ has $a$ vertices. Write $G_{a,b}=P_a\grid P_b$,
with vertices $(r,c)$, $0\le r<a$, $0\le c<b$, adjacent at unit
horizontal or vertical distance. Thus $|V|=ab$ and $|E|=2ab-a-b$.
Cycles are ordinary simple cycles, with no induced-cycle requirement.
A cycle target is \emph{proper} when $L<ab$.
An edge set $S$ is weakly $C_L$-saturated if its missing host edges have
an order in which each added edge is the unique absent edge of a simple
$L$-cycle immediately before its addition. Let $\wsat(G,C_L)$ be the
least size of such a seed.

\begin{theorem}[Proper even spectrum]\label{thm:main}
For all integers $a,b\ge3$ and every even integer $L$ with $8\le L<ab$,
\[
 \wsat(P_a\grid P_b,C_L)=ab-1.
\]
\end{theorem}
\begin{proof}[Lower bound]
A cycle-completing edge has a present complementary path between its
endpoints. It cannot merge components. A seed filling the connected host
must already be connected, and hence has at least $ab-1$ edges.
The constructions below supply the matching tree upper bound.
\end{proof}

The mechanism has two distinct uses of ears. A fixed-target extension
replaces an edge in a present $C_{L-2}$ by a three-edge path through two
new vertices, supporting an attachment under $C_L$. A critical-target
graft instead replaces one seeded edge, present in \emph{every} witness,
by a path through two whole rows. It raises every old witness length by
$2b$ while retaining a new bottom anchor. An ordinary tree order does not
automatically have such a common edge; the new six-row construction is
needed for precisely this reason.

Morrison, Noel and Scott determine grid-cycle weak saturation in the range
$d\ge\ell\ge2$ for $C_{2\ell}$, and ask for the values when
$\ell>d$ \cite{mns}. Our construction addresses the proper-target part of
that question in two dimensions, allowing unequal side lengths. It does not
settle Hamiltonian targets, six-cycles or higher dimensions.

The paper-specific public support record supplies the five finite bases,
the complete formal sources and their replay instructions.
The report named in the final section maps these artifacts to the proof.
The detailed band proofs remain part of this manuscript.

\section{Deficit bands, geometry and the single square obstruction}
All ingredients used here are proved in this manuscript and its
coordinate appendix, with the finite bases supplied as explicit certificates.
\begin{lemma}[Deficit bands]
\label{lem:bands}
Each of the following hosts has a tree order at target $C_{an-d}$:
\begin{enumerate}
\item odd $a\ge3$, $n\ge3$, $1\le d\le n-2$, $d\equiv n\pmod2$;
\item even $a,n\ge4$, even $2\le d\le n-2$;
\item even $a\ge4$, odd $n\ge3$, even $2\le d\le n-1$.
\end{enumerate}
In the first and third cases the far bottom horizontal and far right
lower rung are seeded and belong to every witness. No such bottom-corner
anchor is asserted in the second case. The three-row case is the base of the first band.
\end{lemma}
The constructive arguments appear in the band sections below and
Appendix~\ref{app:literal-deficit-bands}, which specifies every path,
shortening rule, graft phase and boundary convention. For cross-references, call the first case
Theorem~\ref{thm:odd}.
\begin{theorem}[Odd-height band]\label{thm:odd}
The first case of Lemma~\ref{lem:bands} holds with the two stated anchors.
\end{theorem}

\begin{lemma}[Long-cycle interval]\label{lem:interval}
If $a,n\ge3$, $N=an$, $M=\max(a,n)$, and $L$ is even with
$N-M+1\le L<N$, there is a tree order under $C_L$.
\end{lemma}
\begin{proof}
Orient the width as $M$ and put $d=N-L$.
If $N$ is odd, both dimensions are odd and parity gives
$1\le d\le M-2$. If $N,M$ are even, $2\le d\le M-2$;
use the odd-height or even-by-even band as appropriate.
If $N$ is even and $M$ odd, the height is even and at least four,
and $2\le d\le M-1$. This is the third band.
\end{proof}

For cycle shortening in general solid grid graphs, see Sardroud and
Bagheri~\cite{sardroud}. The rectangular case needed here has the following
direct construction.
\begin{lemma}[Protected outside-edge geometry]\label{lem:geometry}
In a rectangle with both dimensions at least three, every outside edge
belongs to a simple $C_{L-2}$ for each proper even target $L\ge8$.
The cycle may depend on the edge.
\end{lemma}
\begin{proof}
Write the rectangle as $R\times n$. By reflection and transposition,
the protected edge may be taken to be the top edge at columns $j,j+1$.
We construct a cycle of every even length $K$ with $4\le K\le Rn$
through this edge, then take $K=L-2$.

If $K<2n$, put $k=K/2$ and use the perimeter of a two-row,
$k$-column ladder. Place its left column at $\min(j,n-k)$.
This interval stays within the rectangle and contains columns $j,j+1$.

Otherwise write $K=hn+2s$, where $h\ge2$ is even and $0\le s<n$.
The $h\times n$ rectangle has a Hamilton cycle containing both entire
horizontal boundary rails: traverse the right column downward, the bottom
rail leftward, then the remaining rows upward in alternating directions
within the first $n-1$ columns, and close along the top rail.
If $s=0$, this is the required cycle.

Suppose $s>0$. If $2s\le n$, replace the $s$ bottom edges at column
pairs $(0,1),(2,3),\ldots,(2s-2,2s-1)$ by three-edge paths through
the next row. This row exists because $hn<K\le Rn$.
The paths have disjoint new vertices and together increase the cycle
length by $2s$.

If $2s>n$, then $s\ge2$ and $h+2\le R$: the alternative $h=R-1$
would give $2s\le n$ from $K\le Rn$.
In the next two rows, take the perimeter of the first $s$ columns and
delete its top edge at columns $s-2,s-1$. The resulting path visits all
$2s$ new vertices. Join its endpoints vertically to the corresponding
bottom edge of the old cycle, replacing that edge.
Again the length increases by $2s$.
Every replacement is internally disjoint from the old cycle, and all
replacements preserve the entire top rail. The resulting cycle is simple
and contains the protected edge.
\end{proof}

\begin{lemma}[Fixed-target enlargement]\label{lem:enlarge}
If a rectangle with sides at least three has a tree order for a proper
even target $L\ge8$, every containing rectangle has a tree order for
the same target, including after transposition.
\end{lemma}
\begin{proof}
It suffices to add one bottom row and then transpose for column additions.
Seed the new row as a full horizontal path with its left attachment,
adding one tree edge per new vertex. Execute the old order first, so the
old rectangle is now complete.
Add the remaining attachments from left to right. For the attachment at
column $j\ge1$, apply Lemma~\ref{lem:geometry} in this complete rectangle
to its bottom boundary edge at columns $j-1,j$. The target remains proper
as the rectangle grows, so the lemma supplies a $C_{L-2}$ through that edge.
Replace the edge by the three-edge path through the two new-row vertices
at those columns. Its horizontal edge is seeded, and its attachment at
$j-1$ is seeded or was restored in the preceding step. Thus exactly the
attachment at $j$ is missing, and the replacement is a simple $C_L$.
After all attachments the enlarged rectangle is complete. Repetition
and transposition give every containing rectangle. Each seeded path meets
the preceding seed in exactly one vertex, so all seeds remain trees.
\end{proof}

\begin{proposition}[Core reduction]\label{prop:cores}
Theorem~\ref{thm:main} follows from the bands, geometry and the three
finite tree certificates on $4\times4$, $5\times5$ and $6\times6$
at targets $C_{12}$, $C_{20}$ and $C_{30}$, respectively, except possibly
at $L=s(s-1)$ in an $s\times s$ square, $s\ge7$.
\end{proposition}
\begin{proof}
Put $s=\min(a,b)$, $M=\max(a,b)$.
For $L<3M$, set $w=\lfloor L/3\rfloor+1$, $d=3w-L$.
Then $d\in\{1,2,3\}$, $d\equiv w\pmod2$, $w\le M$, and
$d\le w-2$. The last inequality is immediate for $w\ge5$;
the smaller cases are $(w,L,d)=(3,8,1),(4,10,2)$.
The three-row band gives a tree on $3\times w$ and enlargement completes the host.
This uses only the anchored three-row band, without importing the full
three-row classification. 
If $L\ge3M$ is not divisible by $M$, set $h=\lceil L/M\rceil$.
Then $4\le h\le s$ and $(h-1)M+1\le L<hM$.
Lemma~\ref{lem:interval} applies to $h\times M$, followed by enlargement.

If $L=hM$, properness gives $3\le h\le s-1$.
When $M\ge h+2$, the core $(h+1)\times(M-1)$ fits and has area
\[
 N'=(h+1)(M-1)=L+M-h-1>L.
\]
Its maximum dimension is $M-1$, and
$N'-(M-1)+1=h(M-1)+1\le L$, so the interval and enlargement apply.
For nonsquares, $M\ge s+1$ always gives $M\ge h+2$.
For squares only $h=s-1$ remains.
At $s=3$ this expression is six, outside the claim.
At $s=4,5,6$, exact tree certificates at $C_{12},C_{20},C_{30}$
are retained and bound to the proof map. They are finite inputs;
the larger classifications need not be imported for these three bases.
\end{proof}

\section{The anchored three-row construction}
Here $n\ge3$, $1\le d\le n-2$, and $d\equiv n\pmod2$.
Write the rows $A,B,C$ and put $t=n-1$, $L=3n-d$. The initial cycle $H$
visits the middle prefix $B_0,\ldots,B_{d-1}$, then appends
\[
 B_c,A_c,A_{c+1},B_{c+1}\quad(c=d,d+2,\ldots,n-2),
\]
then returns along $C_t,C_{t-1},\ldots,C_0$. Its only omitted vertices
are $A_0,\ldots,A_{d-1}$, so its length is $L$. Delete $B_0B_1$ for
every $d$. For $d\ge2$, attach the top path $A_0,\ldots,A_{d-1}$ by
$B_1A_1$.
This is a tree: a cycle minus one edge is a path, and the new path attaches
only once. Its size is $L-1+d=3n-1$. For $d=1$, attach the sole omitted
vertex by $A_0A_1$ instead.

Restore $B_0B_1$. For $d\ge2$, replace the internal vertices
$B_2,\ldots,B_d$ of the segment from $B_1$ to $A_d$ by
$A_1,\ldots,A_{d-1}$. The only new edge is $A_{d-1}A_d$.
Move the left holes by successive switches replacing $A_{c-1}$ by $B_c$
for $c=2,\ldots,d-1$, adding rung $B_cA_c$. A rightward hole sweep then
alternates additions $B_cB_{c+1}$ and $A_{c+1}A_{c+2}$. Reverse the
earlier left switches as reselections of entirely present cycles, then
insert $A_0$ in place of $B_1$ to add $A_0B_0$. A reselection is not an
edge addition. There are exactly $n$ additions in this upper phase.
The $d=1$ branch first inserts $A_0$ at $B_0,B_1,A_1$, then uses the
same rightward moving-hole sweep. Both end lower rungs and the entire
bottom rail are retained throughout.

At the end, the $A/B$ ladder is full and only the $n-2$ internal $B/C$
rungs are absent. Set $Q=(n-d)/2$. At iteration $q=0,\ldots,Q-1$, put
\[
 k=2q+d-1,\qquad s=2q+d.
\]
Take a path from $A_k$ to $B_k$ over columns $0,\ldots,k$ containing
all upper and middle vertices there, with bottom ears at pairs
$(0,1),(2,3),\ldots,(2q-2,2q-1)$. It has $6q+2d$ vertices.
Join it to the Hamilton path of the even-width three-row suffix
$s,\ldots,t$, obtained by deleting its left upper rung. That suffix has
$3(n-s)$ vertices. The resulting cycle has
\[
 (6q+2d)+3(n-2q-d)=3n-d
\]
vertices and has just rung $B_sC_s$ absent. At $q=0$, switches then add
rungs $d-1,d-2,\ldots,1$. At each later $q$, one switch adds rung $s-1$.
This fills exactly $d+2(Q-1)=n-2$ rungs. The suffix always has positive
even width, at least two. Its far bottom horizontal and right lower rung
are retained, including during all switches. Hence the whole order has
$2n-2$ additions and fills the host from a tree.

The expanded proof specifies all prefix and suffix lists, the custody of
earlier rungs and the empty ranges at $d=1,2$ and $d=n-2$. These are
load-bearing details, particularly the positivity of the final suffix.

\section{Odd-height graft: why the deficit is preserved}
Assume an anchored old order on $R$ odd rows and append two rows $D,E$.
Call the old bottom row $C$ and its common far edge $e=C_{t-1}C_t$.
Replace $e$ in the tree by the path through all $2n$ new vertices
\[
 C_{t-1},D_{t-1},D_{t-2},\ldots,D_0,E_0,\ldots,E_t,D_t,C_t.
\]
This subdivides a tree edge, adds $2n$ edges to the seed count, and
inflates every old witness by $2n$ vertices. All old additions remain
legal under target $(R+2)n-d$.

To complete the new interfaces we use two old paths from $C_t$ to
$C_{t-2}$, each of order $Rn-d+1$. One avoids $e$ and one contains it.
In three rows these are explicit zigzags. For odd $n$, begin with two
Hamilton paths and shortcut $(d-1)/2$ disjoint bottom ears away from the
endpoint core. For even $n$, begin with one-hole paths and shortcut
$(d-2)/2$ top ears in the avoiding path and middle ears in the using path.
The top far edge is retained in each path. Inflate it through a full
Hamilton path in the even-height upper old block when $R>3$.

The new path omitting its first vertex has order $2n-1$. Joining it
first to the avoiding old path and then to the using old path adds the
first new interface and restores $e$. Each cycle has
$(Rn-d+1)+(2n-1)=(R+2)n-d$ vertices. An old $Rn-d$ cycle containing the
whole $C$ rail next restores the missing $D$ far edge. Its rail-edge
complements propagate the remaining $C/D$ interfaces leftward against
the new $D/E$ perimeter.

The residual three-row state $C,D,E$ is exactly the post-upper state
of the three-row band. Its $n-2$ lower-rung witnesses have length $3n-d$ and contain
the top far edge. Inflate that edge through the full upper old block,
adding $(R-1)n$ vertices. This finishes the host with target
$(R+2)n-d$. All phases retain the new bottom corner pair. Induction from
the three-row tree proves the odd-height construction.

The endpoint shortenings and their bounds are essential. In particular,
the even-width avoiding path has $(n-2)/2$ available nonfar top ears,
whereas only $(d-2)/2\le(n-4)/2$ are needed. The using path has
$(n-4)/2$ available middle ears. Zero-height inflation is never used.

\section{The even-by-even construction}
The construction uses a four-row post-upper completion with full upper
$T/M$ ladder, lower spanning zigzag $Q$ in $U/V$, and just the two end
$M/U$ interfaces. Its completion cycles retain the top far edge.

An absent lower horizontal shortcuts a three-edge ear of $Q$, leaving
$2n-2$ vertices. Shorten the full upper zigzag by $(d-2)/2$ remote ears,
leaving $2n-d+2$ vertices, and join through the end interfaces. This
adds all $n-1$ missing lower horizontals under target $4n-d$.

For each internal interface $j$, the upper ladder path from column zero
to $j$ is Hamiltonian of order $2n$ for odd $j$, and omits just its remote
zero vertex for even $j$, giving order $2n-1$. Keep it unchanged. Its
far perimeter suffix retains the top far edge. Shorten the corresponding
lower path by $d/2$ pairs for odd $j$ and $(d-2)/2$ pairs for even $j$.
Remote prefix ears can be removed first, then whole rightmost columns
can be peeled from the suffix. The pair capacities are respectively
\[
 n-(j+3)/2\ge n/2,\qquad n-2-j/2\ge n/2-1.
\]
They suffice for every $d\le n-2$. Endpoints are unchanged, and the
joined paths give $4n-d$ vertices. All internal interfaces are filled.

For the four-row tree base, replace the entire bottom rail in the three-row band's
seed and first $n$ upper witnesses by the full two-row zigzag. The seed
gains $n$ edges and each cycle gains $n$ vertices. Then apply the
post-upper completion.

For any larger even height $a$, use the odd old height $R=a-3$ from
Theorem~\ref{thm:odd}. Append three rows through a Hamilton path obtained
by deleting the top far edge of a reflected three-row Hamilton cycle.
The same avoiding/using old endpoint paths restore the old edge and
complete interfaces. The residual four rows have the post-upper state
above. Inflate its protected top edge through the full upper old block,
adding $(R-1)n$ vertices, to obtain target $an-d$. This is a direct graft
from an odd-height order for each even height. It does not require an
unsupported common bottom anchor on the resulting even-height order.

\section{Even height and odd width: the anchored completion}
For $d\ge4$, the four-row base starts with the three-row band at odd deficit
$\delta=d-1$. Replace its complete bottom rail by the near Hamilton
path $E_{n-1}$ in a new two-row ladder, omitting the new lower-left
vertex, and attach that vertex as a leaf. Each old upper witness
gains $n-1$ vertices, so its new length is $4n-d$.
Shortcuts complete the lower horizontals while preserving the two
far bottom anchors. One far horizontal is reserved: its shortcut
would remove an anchor. Add the adjacent middle interface first,
then add the reserved edge using a full lower ladder path and a
shortened upper path. Further internal interfaces use the same
full/near lower paths with shorter upper partners. The $d=2$ base
imports the transposed Theorem~\ref{thm:odd} construction.

The inductive completion needs a different four-row residual state:
a full upper ladder, a lower perimeter, and all intervening rungs.
Its internal lower-rung cycles retain the upper far horizontal and
both bottom anchors. The first new lower rung uses a one-hole upper
ladder path at column $d$. Subsequent witnesses split the bottom rail
at the previous/new rung, use a short adjacent pair in its upper rail,
and a disjoint long path through the full top ladder. At $d=n-1$
the general gap is too wide; a separate near Hamilton path with one
remote ear removed supplies exactly $4n-d$ vertices. Empty ranges
at $n=3$ are handled directly.

Explicit old endpoint paths of order $Rn-d+1$, respectively avoiding
and using the old bottom far edge, restore it after the two-row graft.
An $Rn-d$ cycle with the whole old bottom rail then propagates the
new interfaces. Inflate the protected top edge of the four-row
completion through the full upper even block. The resulting cycles
have length $(R+2)n-d$ and keep the two new bottom anchors. This
induction covers every even height. The exact coordinate proof gives
the endpoint lists, shortening capacities and maximum-deficit branch.
The three deficit-band families use the exact coordinate arguments in
Appendix~\ref{app:literal-deficit-bands}. A fresh literal implementation
and an independently written graph checker replay their specified orders
in the finite domains recorded below. The universal conclusions follow
from the written partition, capacity and induction arguments, rather than
from those finite domains alone.

\section{An anchored six-row base}\label{sec:six}
\begin{theorem}[Six-row common-anchor order]\label{thm:six}
For every even $n\ge8$, $G_{6,n}$ has a $6n-1$ tree order under $C_{5n}$
with the seeded edge $F_qF_{q+1}$ in every witness, where rows
$A,B,C,D,E,F$ have indices $0,\ldots,5$ and $q=n-4$.
\end{theorem}
Widths eight and ten use exact separately searched certificates, checked
by the producer-free reference checker. They are indispensable finite
bases, not instances of the formulas below. We give the symbolic argument
for every even $n\ge12$.

Throughout, $t=n-1$; row segments include endpoints, and a displayed
cycle closes to its first vertex. Empty index ranges contribute nothing.
Define the initial tree through the following paths:
\[
 P=B_0,B_1,C_1,C_2,B_2,\ldots,B_t.
\]
Build $Q$ from $C_0$ to $C_t$ using the blocks
\[
 D_c,E_c,F_c,F_{c+1},E_{c+1},D_{c+1}
 \quad(c=0,2,\ldots,n-2).
\]
Prepend $C_0$ and append $C_t$. Between the blocks starting at $c$
and $c+2$, where $c=0,2,\ldots,n-4$, insert $C_{c+1},C_{c+2}$
when $c\ge2$; between the first two blocks insert nothing.
Thus $Q$ has $4n-2$ vertices, all of $D,E,F$ and all $C$ vertices
except $C_1,C_2$.
The cycle $H=P,\operatorname{reverse}(Q)$ has $5n$ vertices.
Delete $B_0B_1$ and attach the full $A$ rail by $A_0B_0$.
This is a spanning tree with $6n-1$ edges, including the designated anchor.

\subsection{Retaining the safe early steps}
For a path $X$, write $\overleftarrow X$ for its reversal. The first
$n+1$ additions, in order, are the following; each displayed list is a
cycle, closed to its first vertex:
\begin{align*}
 B_0B_1 &: \quad H;\\
 A_tB_t &: \quad B_0,A_0,A_1,\ldots,A_t,B_t,\overleftarrow Q;\\
 A_1B_1 &: \quad B_0,B_1,A_1,A_2,\ldots,A_t,B_t,\overleftarrow Q;\\
 B_1B_2 &: \quad B_0,A_0,A_1,B_1,B_2,\ldots,B_t,\overleftarrow Q;\\
 A_jB_j &: \quad B_0,B_1,\ldots,B_j,A_j,A_{j+1},\ldots,A_t,B_t,
                  \overleftarrow Q
                  \quad(j=2,3,\ldots,t-1).
\end{align*}
The last line is executed in increasing $j$. In each line after the
first, the upper path has $n+2$ distinct vertices and is disjoint from
$Q$, which has $4n-2$ vertices. The joins to $Q$ are the seeded edges
$B_tC_t$ and $C_0B_0$. The second line uses the seeded $A$ rail; the
third uses the newly restored $B_0B_1$; the fourth uses the newly added
$A_1B_1$; and the remaining lines use the now full $B$ rail.
Thus the indicated edge is the only missing edge in each cycle.
Every cycle retains the whole of $Q$, hence the anchor. Exactly the
missing edges of the top $A/B$ ladder have been added, so that ladder
is now full and the lower seed edges have not changed.

Here are explicit buffers for the lower shortcuts. Their endpoints are
$B_0,B_t$:
\begin{align*}
 U_3={}&B_0,A_0,A_1,B_1,B_2,A_2,A_3,B_3,B_4,\ldots,B_t;\\
 U_5={}&B_0,A_0,A_1,B_1,C_1,C_2,B_2,A_2,A_3,B_3,B_4,\ldots,B_t;\\
 U_7={}&B_0,A_0,A_1,B_1,C_1,C_2,B_2,A_2,A_3,B_3,B_4,A_4,A_5,
             B_5,B_6,\ldots,B_t.
\end{align*}
They have respectively $n+4,n+6,n+8$ vertices. All their edges are
present: the $A/B$ edges lie in the completed top ladder, and the
$C_1,C_2$ ear is seeded. Their only possible vertices outside the top two rows are
precisely $C_1,C_2$, which do not occur in $Q$.

A cut $c$ in a row means the edge from column $c$ to column $c+1$.
The following table specifies every shortcut. The middle column gives
a contiguous subpath of $Q$, in either orientation; its length in edges
is $\ell$. Replace that subpath by the single target edge, obtaining
$Q'$, and use the cycle $U_\ell,\overleftarrow{Q'}$.
\[
\begin{array}{c|l|c}
\text{target and domain}&\text{replaced subpath}&\ell\\\hline
 D_cD_{c+1},\ c=0,2,\ldots,n-2
  &D_c,E_c,F_c,F_{c+1},E_{c+1},D_{c+1}&5\\
 D_cD_{c+1},\ c=3,5,\ldots,n-3
  &D_c,C_c,C_{c+1},D_{c+1}&3\\
 E_cE_{c+1},\ c=0,2,\ldots,n-2
  &E_c,F_c,F_{c+1},E_{c+1}&3\\
 E_1E_2&E_1,D_1,D_2,E_2&3\\
 E_cE_{c+1},\ c=3,5,\ldots,n-3
  &E_c,D_c,C_c,C_{c+1},D_{c+1},E_{c+1}&5\\
 F_1F_2&F_1,E_1,D_1,D_2,E_2,F_2&5\\
 F_cF_{c+1},\ c=3,5,\ldots,n-3
  &F_c,E_c,D_c,C_c,C_{c+1},D_{c+1},E_{c+1},F_{c+1}&7\\
 C_cC_{c+1},\ c=4,6,\ldots,n-2
  &C_c,D_c,E_c,F_c,F_{c+1},E_{c+1},D_{c+1},C_{c+1}&7
\end{array}
\]
Execute the table from top to bottom, and each indexed row in increasing
$c$, subject to the three omissions below. The shortened path has
$4n-\ell-1$ vertices, disjoint from its buffer, so the resulting cycle
has $(4n-\ell-1)+(n+\ell+1)=5n$ vertices. Its only unseeded lower edge
is its requested shortcut. Consequently none of these witnesses requires
an earlier shortcut.

The numbers of targets in rows $D,E,F,C$ are respectively
$n-2,n-1,n/2-1,n/2-2$, giving $3n-6$ targets. Exactly three detours
contain the anchor:
\[
 C_qC_{q+1},\qquad D_qD_{q+1},\qquad E_qE_{q+1}.
\]
Omit these three targets. All other $3n-9$ cycles retain the anchor.
The resulting graph has full $A/B$ ladder; full $D,E,F$ rows except
the cuts $D_qD_{q+1},E_qE_{q+1}$; missing $C$ cuts
$C_0C_1,C_2C_3,C_qC_{q+1}$; missing $C/D$ rungs at columns one and
two; and only the seeded $B/C$ interfaces at $0,1,2,t$.

\subsection{Five new steps}
First add $B_3C_3$ using the closed list consisting of
\begin{align*}
 &B_3,B_2,C_2,C_1,B_1,A_1,\ldots,A_4,B_4,B_5,A_5,\ldots,A_t,B_t;\\
 &\operatorname{reverse}(Q)\text{ from }C_t\text{ through }E_4;\\
 &E_3,F_3,F_2,F_1,F_0,E_0,D_0,D_1,D_2,D_3,C_3.
\end{align*}
The parts have $n+7,4n-18,11$ vertices. Here $E_4$ has position 16
in zero-based $Q$. All joins are present except the closing interface;
the suffix retains the anchor since $q\ge8$.

Next add $C_0C_1$ with
\begin{align*}
 &C_0,B_0,A_0,\ldots,A_t,B_t;\\
 &\operatorname{reverse}(Q)\text{ from }C_t\text{ through }E_4;\\
 &E_3,F_3,F_2,E_2,E_1,E_0,D_0,D_1,D_2,D_3,C_3,B_3,B_2,B_1,C_1.
\end{align*}
The counts are $n+3,4n-18,15$. The new interface $C_3B_3$ is available.
Only the closing $C_1C_0$ is absent, and the anchor remains in the suffix.

For $B_{q+1}C_{q+1}$, start at $B_{q+1}$, descend the $A$ rail from
$A_{q+1}$ to $A_0$, inserting $B_8,B_7$ at cut $A_8A_7$,
$B_6,B_5$ at $A_6A_5$, and $B_4,B_3$ at $A_4A_3$.
Finish the upper path at $B_0,B_1,B_2$. It has $n+8$ vertices.
Append $C_2,C_1$ and the forward $Q$ prefix from $C_0$ through
$C_{q+1}$. This visits all four lower rows in columns $0,\ldots,n-3$,
so has $4n-8$ vertices, including the anchor. The three ears are disjoint
and fit because $q+1\ge9$. Only the closing remote interface is absent.

Put $h=n/2+1$. Add the skipped $C$ cut using
\begin{align*}
 &C_q,C_{q-1},\ldots,C_3,B_3,A_3,A_2,A_1,A_0,B_0,B_1,B_2,C_2,C_1,C_0;\\
 &\text{all }D/E/F\text{ paired blocks at }c=0,2,\ldots,q-2;\\
 &D_q,E_q,F_q,F_{q+1},F_{q+2},F_t,E_t,D_t,C_t;\\
 &B_t,A_t,A_{t-1},\ldots,A_h,B_h,B_{h+1},\ldots,B_{q+1},C_{q+1}.
\end{align*}
Here $q+2=t-1$, so the displayed $F$-row segment is consecutive.
The paired-block connectors are filled $D$ cuts; the odd $F$ cut
and remote interface are already present. The lower rows contribute
$(3n-4)+(n-1)=4n-5$ vertices, the upper rows $8+(n-3)=n+5$.
Since $7\le h\le q+1$, the upper pieces are disjoint.
This cycle has $5n$ vertices, contains the anchor and closes only the
missing $C_{q+1}C_q$.

Put $h'=n/2+3$. Add the skipped $D$ cut using
\begin{align*}
 &D_q,C_q,C_{q-1},\ldots,C_3,B_3,A_3,A_2,A_1,A_0,B_0,B_1,B_2,C_2,C_1,C_0;\\
 &\text{all }D/E/F\text{ paired blocks at }c=0,2,\ldots,q-4;\\
 &D_{q-2},D_{q-1},E_{q-1},E_{q-2},F_{q-2},F_{q-1},\ldots,F_t,E_t,D_t,C_t;\\
 &B_t,A_t,A_{t-1},\ldots,A_{h'},B_{h'},\ldots,B_{q+1};\\
 &C_{q+1},C_{q+2},D_{q+2},E_{q+2},E_{q+1},D_{q+1}.
\end{align*}
It uses neither the absent $E$ cut nor the absent core rungs.
It has all $n$ $C$ vertices, $3n-1$ $D/E/F$ vertices (only $E_q$ is
omitted), eight left upper vertices and $n-7$ right upper vertices.
The sum is $5n$ and $9\le h'\le q+1$. Its closing edge is the requested
$D$ cut, and its full bottom tail retains the anchor.

\subsection{Completing without the remaining \texorpdfstring{$E$}{E} cut}
Define $W$, a path from $E_t$ to $E_0$, by concatenating
\[
 E_{c+1},F_{c+1},F_c,E_c\qquad(c=n-2,n-4,\ldots,0),
\]
and replacing the final block $E_1,F_1,F_0,E_0$ by $E_1,E_0$.
Thus $W$ has $2n-2$ distinct vertices: all $E$ vertices and all $F$
vertices except $F_0,F_1$. Its connectors in row $E$ have odd cuts,
apart from cut zero. Since $q=n-4\ge8$ is even, $W$ avoids the still
missing $E_qE_{q+1}$. Its $F$ edges include every positive even cut,
in particular the anchor. All its edges are present at this stage.

For $1\le j\le t$, let
\[
 U^{(j)}=B_{j-1},\ldots,B_0,
 A_0,\ldots,A_t,B_t,\ldots,B_j.
\]
This is the full $A/B$ perimeter with $B_{j-1}B_j$ deleted, oriented
from $B_{j-1}$ to $B_j$; it has $2n$ distinct vertices. Put
\begin{align*}
 L_1&=D_1,D_2,\ldots,D_t,W,D_0,\\
 L_2&=D_2,D_3,\ldots,D_t,W,D_0,D_1,\\
 L_3&=D_3,D_4,\ldots,D_t,W,D_0,D_1.
\end{align*}
Their lengths in vertices are $3n-2,3n-2,3n-3$, respectively.
Add the following three edges in order, using the indicated closed lists:
\begin{align*}
 C_1D_1 &: \quad C_1,L_1,C_0,U^{(1)};\\
 C_2D_2 &: \quad C_2,L_2,C_1,U^{(2)};\\
 C_2C_3 &: \quad C_2,C_3,L_3,C_1,U^{(2)}.
\end{align*}
The row pieces are disjoint; each list has $5n$ vertices. The $D$ rail
is already full, including its formerly skipped cut. The first cycle
uses the seeded joins $D_0C_0,C_0B_0,B_1C_1$; the second uses the
just restored $D_1C_1$ and the seeded interfaces at one and two; and
the third additionally uses the seeded $C_3D_3$. Every other join is
on the displayed paths. Therefore each target is the unique missing
edge of its cycle. All three contain the anchor in $W$ and avoid the
missing $E$ cut. The $C$ rail and all $C/D$ rungs are now full.

Let $K$ be the closed list $D_0,D_1,\ldots,D_t,W$. It is a simple
$(3n-2)$-cycle with the full $D$ rail and the anchor, and avoids the
missing $E$ cut. For each remaining interface $B_jC_j$, take
$U^{(j)}$, then $C_j$, the path in $K$ from $D_j$ to $D_{j-1}$
obtained by deleting $D_{j-1}D_j$, and finally $C_{j-1}$.
The parts have $2n,1,3n-2,1$ vertices. The lower path retains the anchor.
Execute $j=3,\ldots,t-1$ increasingly, skipping $3$ and $q+1$,
which are already filled. The predecessor interface is always present,
so each cycle has only its requested interface missing. This adds $n-6$
edges and preserves the anchor.

The sole remaining edge is $E_qE_{q+1}$. Set $b=n/2-1$ and use
\begin{align*}
 &A_0,B_0,C_0,D_0,E_0,F_0,F_1,\ldots,F_t;\\
 &E_t,E_{t-1},\ldots,E_1,D_1,D_2,\ldots,D_t;\\
 &C_t,C_{t-1},\ldots,C_1,B_1,B_2,\ldots,B_b,A_b,A_{b-1},\ldots,A_1.
\end{align*}
All $4n$ lower vertices and $n$ upper vertices occur, with no repeats.
It contains the missing $E$ cut and the seeded anchor, and all other
edges are present. The addition count is
\[
 (n+1)+(3n-9)+5+3+(n-6)+1=5n-5,
\]
exactly $(11n-6)-(6n-1)$. Every missing edge has a specified phase.
This proves the symbolic construction for all even $n\ge12$; the two
exact checked small bases finish Theorem~\ref{thm:six}.

\section{A two-row critical graft and the odd-square base}
\label{sec:graft}
\begin{lemma}[Critical common-anchor graft]\label{lem:graft}
Suppose $n\ge7$ and an $r\times n$ tree order for $C_{n(r-1)}$
has seeded bottom anchor at columns $q=n-4,q+1$ in every witness.
It extends to height $r+2$ with target $C_{n(r+1)}$ and the corresponding
new bottom anchor when either $r\ge3$ is odd, or $r\ge6$ and $n$ are even.
\end{lemma}
\begin{proof}
Label the last old rows $A=r-3,B=r-2,C=r-1$ and new rows $D=r,E=r+1$.
Write $t=n-1$ and replace $e=C_qC_{q+1}$ in the tree by
\[
 C_q,D_q,\ldots,D_0,E_0,\ldots,E_t,D_t,\ldots,D_{q+1},C_{q+1}.
\]
This subdivides a tree edge through $2n$ distinct new vertices.
Replace the same edge in every old witness by this path. Each cycle
gains $2n$ vertices and retains its unique absent old edge and the new
anchor $E_qE_{q+1}$. Execute the old order; the old host is full except $e$.

Define paths
\begin{align*}
 X={}&C_0,\ldots,C_{q-1},B_{q-1},\ldots,B_0,A_0,\ldots,A_t,B_t,C_t,\ldots,C_{q+1};\\
 Y={}&C_0,\ldots,C_{q-1},B_{q-1},\ldots,B_0,A_0,\ldots,A_{t-1},B_{t-1},\ldots,B_q,C_q;\\
 Z={}&C_0,B_0,A_0,\ldots,A_t,B_t,\ldots,B_2,C_2,\ldots,C_t;\\
 T={}&D_{q+1},\ldots,D_t,E_t,\ldots,E_0,D_0.
\end{align*}
Their orders are $3n-4,3n-5,3n-2,n+4$ respectively; $X,Y$ avoid $e$.
At local height three, the cycles $X+T$, $Y+[C_{q+1}]+T$,
$Y+[D_q]+T$ add, in order,
$C_0D_0,e,D_qD_{q+1}$. Each has $4n$ vertices and contains the full
$E$ rail. The second uses the first new interface; the third also uses
the seeded $C_qD_q$. Exactly the designated edge is absent at each step.

For larger $r$, inflate $A_{t-1}A_t$ in $X,Z$ and $A_{t-2}A_{t-1}$
in $Y$ through all old rows $0,\ldots,r-4$.
For even block height $k=r-3$, a Hamilton cycle $J^{\mathrm{gr}}(k,n)$ follows the
full left column downward, then rows $k-1,\ldots,0$ over columns
$1,\ldots,t$, increasing on odd rows and decreasing on even rows.
It contains the full bottom rail. Deleting the required bottom edge
and adjoining the two vertical connectors replaces the specified $A$
edge by a path through the whole block, adding $n(r-3)$ vertices.
For odd $k\ge3$ and even $n$, rotate $J^{\mathrm{gr}}(n,k)$ by
$(i,j)\mapsto(k-1-j,i)$. Its full left side maps to the full bottom
rail, so the same cut argument works. Both cases give simple local
cycles of length $4n+n(r-3)=n(r+1)$. At $r=3$ use no block.

For ladder rows $S,T'$ put
\[
 H(S,T',j-1)=T'_{j-1},\ldots,T'_0,S_0,\ldots,S_t,T'_t,\ldots,T'_j.
\]
This is a full $2n$-vertex path, omitting only the inner cut $j-1,j$.
Join $H(B,C,j-1)$ to the reverse of $H(E,D,j-1)$ at columns $j-1,j$.
Add $C_jD_j$ first for $j=1,\ldots,q-1$, then $j=q+2,\ldots,t$.
The predecessor attachment exists because $0,q,q+1$ are filled or
seeded and each remaining range is consecutive. These $n-3$ cycles
have $4n$ local vertices and full $B$ and $E$ rails.
For $r>3$ inflate the $B$ far edge through old rows $1,\ldots,r-3$,
again inserting $n(r-3)$ vertices disjoint from the local four rows.

Add $D_1E_1$ with
\[
 Z,D_t,E_t,\ldots,E_1,D_1,D_0.
\]
It has $(3n-2)+(n+2)=4n$ local vertices. For $r>3$, inflate
$A_{t-1}A_t$ in its $Z$ segment through rows $0,\ldots,r-4$
as above. Column reflection of this complete inflated cycle adds rung
$n-2$; its inflation is reflected with it. At $r=3$ use the local
cycles without inflation. Both retain the anchor, since the bottom
interval contains its columns.
For $j=2,\ldots,q$ use
\begin{align*}
 W_j={}&D_0,E_0,\ldots,E_{j-1},D_{j-1},\ldots,D_1,C_1,\ldots,C_{n-2},\\
       &D_{n-2},\ldots,D_j,E_j,\ldots,E_t,D_t,C_t,B_t,\ldots,B_0,C_0.
\end{align*}
The disjoint row ranges total $4n$ vertices. The previous rung $j-1$
is available; only $D_jE_j$ is absent. The omitted bottom cut is
$j-1,j$, which never equals $q,q+1$. Finally reflect $W_2$ to add
rung $n-3=q+1$, using known rung $n-2$. Its omitted bottom cut is
$q+1,q+2$. All these cycles have the full $B$ rail. For $r>3$, inflate
$B_{t-1}B_t$ through rows $1,\ldots,r-3$, using the block-cycle
construction above shifted down by one row. Reflect this inflation
along with the reflected $W_2$ cycle. At $r=3$ use the local cycles
without inflation.

The completion contributes $3+(n-3)+(n-2)=2n-2$ additions, exactly
the increase in host missing edges after adding $2n$ tree edges.
It fills every old omission, attachment and internal lower rung while
keeping the new bottom anchor. This completes the graft.
\end{proof}

\begin{theorem}[Even critical orders]\label{thm:evencritical}
For even $n\ge8$ and even $r\ge6$, $G_{r,n}$ has a tree order for
$C_{n(r-1)}$ with seeded bottom anchor at $q=n-4,q+1$ in every witness.
\end{theorem}
\begin{proof}
Start from Theorem~\ref{thm:six} at $r=6$ and apply Lemma~\ref{lem:graft} repeatedly.
The first odd inflation block has height three, so no height-one
Hamilton block is assumed. Taking $r=n$ covers every even square $n\ge8$.
\end{proof}

\begin{proposition}[Odd-height critical orders]
\label{prop:oddcritical}
For $n\ge7$ and odd $r\ge3$, there is an anchored tree order for
$C_{n(r-1)}$ with the same bottom anchor.
\end{proposition}
\begin{proof}
Set $w=n-2$, $d=n-6=w-4$. Then $w\ge5$, $1\le d\le w-2$,
$d\equiv w\pmod2$ and $3w-d=2n$.
The three-row band gives an anchored $3\times w$ tree whose far bottom anchor is
at $q,q+1$. Seed each of the next two columns by its two vertical edges
and top attachment. Complete the old order first.
For the first column use the three-row perimeter over columns
$0,\ldots,n-3$; for the second use columns $1,\ldots,n-2$.
Each perimeter has $2n-2$ vertices and contains the anchor, including
at the smallest width seven. For each column, form two separate witnesses
from its original perimeter. Replace the upper right vertical by a
two-vertex ear to add the new middle attachment. Then replace the lower
right vertical of the original perimeter by the analogous ear to add the
bottom attachment. The latter ear uses the middle attachment just added.
All four additions have target
$2n$ and preserve the anchor. The seed has $3n-1$ edges.
Lemma~\ref{lem:graft} now inducts over odd heights.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Proposition~\ref{prop:cores} leaves only square targets $s(s-1)$,
$s\ge7$. For odd $s$ apply Proposition~\ref{prop:oddcritical} with
$r=n=s$. For even $s\ge8$ apply Theorem~\ref{thm:evencritical} with $r=n=s$.
The three smaller exceptional targets already have exact tree certificates.
This covers every permitted $a,b,L$. The component lower bound matches
the constructed $ab-1$ seeds. No monotonicity in target length is used.
\end{proof}

\section{Scope, further extensions, and assurance}
Theorem~\ref{thm:main} covers every rectangular grid with $a,b\ge3$
and every even target length $8\le L<ab$, and supplies an attaining
spanning tree. The minimum is over arbitrary seeds; the tree property
belongs to the construction. The strict inequality $L<ab$ is essential
to this edition's scope. Hamilton targets, shorter targets and narrower
grids have separate arguments and are not incorporated by changing that
inequality or a dimension hypothesis.

The construction also proves the stated common-anchor properties used by
its grafts. These are stronger than the numerical weak-saturation value
and are retained explicitly in the supporting proofs. Useful further
directions include simplifying the path templates, seeking common
construction principles across the different deficit bands, and
determining which anchored constructions extend to other grid hosts.
These directions are not additional conclusions of the present theorem.

\paragraph{Proof dependencies and verification.}
The proof combines the component lower bound, three explicit deficit
bands, protected-edge enlargement, anchored six-row orders and two-row
grafts. The mathematical arguments, including the protected-edge geometry,
are given here and in the coordinate appendix. Five finite bases complete
the construction: three small critical squares and the anchored six-row
orders of widths eight and ten. Their literal certificates and a separate
graph checker are included in the supplement.

The full parameter range, all five finite bases, construction geometry,
chronological legality, common anchors and complete terminal host have
formal proofs in Lean 4.19.0 with the pinned Mathlib dependencies. The
checked final statements use the ordinary seed minimum and simple-cycle
definitions of this paper. Strict kernel checking, logical-dependency
inspection and exact theorem-type checks cover these statements and their
declared logical dependencies. The formal trust base is the pinned Lean system
and dependencies, with the standard logical axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The verification record
identifies the checked statements and their correspondence to the paper.
The formal graft obtains the stated existence and anchor conclusions using
an alternative protected cycle; the displayed graft block cycles and their
cut paths have separate formal proofs.
The formal and displayed six-row orders agree at the seed, completed
top-ladder, post-catalog and post-core interfaces. The printed catalog
order and third lower witness are not the literal formal choices;
their legality and the common endpoint graphs are proved directly in
Section~\ref{sec:six}.

\paragraph{AI assistance and assessment.}
AI systems contributed substantive constructions, proofs, programs,
verification, literature work and exposition. Robert Barritz directed
the research, selected the scope, arranged the checks and retains release
and correction responsibility. Mathematical technical assessment used
AI review and mechanical verification; no qualified human mathematical
examination or personal technical reconstruction by the author is
credited. Specialist understandability was assessed prospectively from
the standalone argument, coordinate appendix and exact proof map; it
has not been validated by an actual human-specialist reading.

\paragraph{Reproducibility and corrections.}
The paper-specific public support record, version 1, supplied with this
article as
\nolinkurl{GRID_CYCLE_PROPER_CYCLES_PUBLIC_SUPPORT_V1.zip},
contains the exact proof sources, finite certificates, checkers, claim
and dependency maps, and
\nolinkurl{reports/PROPER_VERIFICATION_AND_REPRODUCIBILITY.md}, version 1.
The report separates the quick finite graph replay, source-integrity
checks and full formal rebuild, and gives their exact inputs, expected
outputs and dependency recipes. Operational execution and review records
are subordinate to the mathematical account. Original contributed
material is offered under CC0-1.0; third-party works and software retain
their own rights. Questions and possible corrections may be submitted
through \href{https://tally.so/r/XxVr7O}{the research feedback form},
identifying the affected theorem and edition.

\paragraph{Research standard.}
Under AIM-R v2.4.2~\cite{aimr}, the result has established status by the
formal-proof route. This is an assurance classification, separate from the
mathematical theorem and from human peer review. The support record documents the achieved verification
coverage, formal trust base, AI assistance, actual human role and release
decision. Established status records the completed verification route;
it does not represent human peer review, worldwide novelty certification
or a guarantee supplied by the repository.

\appendix
\section{Explicit paths for the deficit bands}
\label{app:literal-deficit-bands}

This appendix supplies the path formulas and edge-state arguments for the
three deficit-band constructions. Coordinates are zero-indexed. In each
local template, letters denote consecutive rows from top to bottom, and
$X_j$ is the vertex in row $X$ and column $j$. Put $t=n-1$. A displayed
row segment includes both endpoints and follows the displayed direction.
An ascending index range with its upper end below its lower end is empty;
a descending range with its lower end above its upper end is empty.
A singleton range lists its vertex once. Cyclic lists have no repeated closing vertex; their last and first
vertices are joined. Replacing an edge or segment below changes the chosen
witness, not the current saturation graph. Thus no present edge is deleted
by a witness replacement.

Every proposed addition is certified by a simple cycle containing that
edge and otherwise using present edges. Such an addition cannot merge
components. Consequently a seed filling the connected $a$-by-$n$ grid
has at least $an-1$ edges. In the constructions below the seed is a
spanning tree, so it remains to prove the stated addition orders.

\subsection{Ladder paths and even-height blocks}
\label{app:literal-paths}

Let $A$ be the remote row and $B$ the interface row of a full two-row
ladder. The names may be reflected vertically. For odd $j$, define
$F_j$, from $B_0$ to $B_j$, by its prefix
\[
 B_0,A_0,A_1,B_1,B_2,A_2,A_3,B_3,\ldots,A_j,B_j.
\]
More precisely, for $c=0,2,\ldots,j-1$, append
$A_c,A_{c+1},B_{c+1}$ and then $B_{c+2}$ if $c+2\le j$.
For even $j\ge2$, define $E_j$ by the prefix
\[
 B_0,B_1,A_1,A_2,B_2,B_3,A_3,A_4,B_4,\ldots,A_j,B_j;
\]
after $B_0,B_1$, the analogous pair blocks have starts
$c=1,3,\ldots,j-1$.
If $j<t$, replace the final rung $A_jB_j$ in either prefix by
\[
 A_j,A_{j+1},\ldots,A_t,B_t,B_{t-1},\ldots,B_j.
\]
The pair blocks partition the prefix vertices; the suffix introduces only
vertices in larger columns. Hence $F_j$ is a simple Hamilton path of
order $2n$, whereas $E_j$ has order $2n-1$ and omits only $A_0$.
Their endpoints remain $B_0,B_j$, including a width-one suffix.

For odd $j\ge3$, the path $G_j$ is obtained from $F_j$ by replacing
$B_0,A_0,A_1,B_1$ by $B_0,B_1$. For $j=1$, $F_1$ is the perimeter
path and $G_1$ instead replaces
\[
 A_{t-1},A_t,B_t,B_{t-1}\quad\hbox{by}\quad A_{t-1},B_{t-1}.
\]
For $n\ge3$ these are simple paths of order $2n-2$ with unchanged
endpoints. The $j=1,n=3$ recipe retains its endpoint $B_1$.

We use the following exact shortening convention. In $F_j$, remove
remote ears
$B_c,A_c,A_{c+1},B_{c+1}$ at starts $c=0,2,\ldots,j-3$;
in $E_j$, use starts $c=1,3,\ldots,j-3$. Replace each by its two
interface endpoints. Use these ears first, in increasing start order.
If further shortening is needed, successively peel the rightmost whole
columns from the perimeter suffix: for $c=t,t-1,\ldots,j+1$, replace
\[
 A_{c-1},A_c,B_c,B_{c-1}\quad\hbox{by}\quad A_{c-1},B_{c-1}.
\]
Each operation removes two vertices, uses an edge of the full ladder,
and preserves the endpoints. The remote ears and the suffix peels have
disjoint removed vertices. Their capacities are
\[
 \frac{j-1}{2}+n-1-j=n-\frac{j+3}{2}\quad(F_j),\qquad
 \frac{j-2}{2}+n-1-j=n-2-\frac j2\quad(E_j).
\]
The last prefix pair is excluded because its rung is expanded into the
suffix. Each peel creates the rung needed for the next peel.

For even $n\ge2$, the baseline three-row Hamilton cycle $K$ on $A,B,C$
is the cyclic list
\[
 B_0,A_0,A_1,B_1,B_2,A_2,A_3,B_3,\ldots,B_t,C_t,C_{t-1},\ldots,C_0.
\]
Its $A/B$ pair blocks have starts $0,2,\ldots,n-2$. It contains all
$A/B$ rungs, the $A$ horizontals at even cuts, the $B$ horizontals at
odd cuts, the entire $C$ rail and only the two $B/C$ end rungs. The
blocks and the rail partition the $3n$ vertices. At $n=2$ this is
the ordinary $6$-cycle. Deleting its left upper rung gives the
Hamilton suffix path used in the three-row construction.

For positive even $h\ge2$, define a Hamilton cycle $J(h,n)$ in a full
$h$-by-$n$ block by traversing row zero from $0$ to $t$, the rightmost
column down to row $h-1$, the bottom row from $t-1$ down to zero,
then rows $h-2,h-3,\ldots,1$, over columns $0,\ldots,t-1$ left-to-right
on even rows and right-to-left on odd rows. These ranges partition all
vertices. Each intervening join is vertical, and the last vertex
$(1,0)$ closes to $(0,0)$. Its entire bottom rail is included. At
$h=2$ the intervening-row range is empty and $J$ is the ladder
perimeter. Delete the bottom far edge to obtain a Hamilton path
$Q(h,n)$ between $(h-1,t-1)$ and $(h-1,t)$.

To inflate a template lying below this block, replace its top far
horizontal by $Q(h,n)$ with the two vertical joins. The inserted
vertices are disjoint from the template, so the result remains simple,
gains exactly $hn$ vertices and preserves all bottom edges and path
endpoints. Either traversal direction uses the same path, reversed
when necessary. When $h=0$ we make no replacement; no zero-height
Hamilton cycle is assumed.

\subsection{The anchored odd-height band }
\label{app:literal-c30}

Fix $n\ge3$ and
\[
 1\le d\le n-2,\qquad d\equiv n\pmod2.
\]
The three-row anchored construction (three-row band) has a tree seed, $n$ upper
additions and $n-2$ lower additions under $C_{3n-d}$. Its initial
cycle is
\[
 (B_c)_{c=0,\ldots,d-1},
 \quad(B_c,A_c,A_{c+1},B_{c+1})_{c=d,d+2,\ldots,n-2},
 \quad C_t,C_{t-1},\ldots,C_0.
\]
It omits $A_0,\ldots,A_{d-1}$ and retains the complete $C$ rail.
For $d\ge2$, delete $B_0B_1$ and attach the omitted vertices
by the path $A_0,A_1,\ldots,A_{d-1}$ together with the rung
$B_1A_1$. The original cycle minus one edge is a path; the
attachment is a tree meeting it only at $B_1$. The seed
therefore has $(3n-d-1)+d=3n-1$ edges and is a spanning tree.
For $d=1$, use the same cycle minus $B_0B_1$ and attach
$A_0A_1$ instead.

Here are the first $n$ additions explicitly. Restore $B_0B_1$.
For $d\ge2$, replace the segment
$B_1,B_2,\ldots,B_d,A_d$ by
$B_1,A_1,\ldots,A_{d-1},A_d$, adding only
$A_{d-1}A_d$. The $d-1$ internal replacement vertices
were omitted, and all other new segment edges are seeded.
For $c=2,3,\ldots,d-1$, replace
$B_{c-1},A_{c-1},A_c$ by $B_{c-1},B_c,A_c$,
adding rung $B_cA_c$; $B_c$ was omitted and its
horizontal attachment is in the initial middle prefix.
The moving hole is then $B_d$. For
$c=d,d+2,\ldots,n-2$, replace
$A_c,A_{c+1},B_{c+1}$ by $A_c,B_c,B_{c+1}$,
adding $B_cB_{c+1}$. If $c+1<t$, replace
$B_{c+1},B_{c+2},A_{c+2}$ by
$B_{c+1},A_{c+1},A_{c+2}$, adding
$A_{c+1}A_{c+2}$. Each new internal vertex is
the current omitted vertex. Earlier switches touch
only smaller columns, so the later segments remain
intact. The moving hole ends at $A_t$.
Next, for $c=d-1,d-2,\ldots,2$, reselect the cycle
by replacing $B_{c-1},B_c,A_c$ with
$B_{c-1},A_{c-1},A_c$. Both replacement edges
are already present: the rung at one was seeded,
the other required rungs were added by the left
sweep, and the top horizontal is seeded. These
are no additions. Finally replace $B_0,B_1,A_1$
with $B_0,A_0,A_1$, adding $B_0A_0$.
The addition count is
$1+1+(d-2)+(n-d-1)+1=n$.

For $d=1$, after the restoration replace
$A_1,B_1,B_0$ with $A_1,A_0,B_0$,
adding $A_0B_0$ and moving the hole to $B_1$.
Use the same right sweep with starts
$c=1,3,\ldots,n-2$, including its optional
between-pair switches. Its count, with the
first two additions, is
$2+(n-1)/2+(n-3)/2=n$.
In either branch the entire upper ladder is now
full, and the bottom rail and both lower end
rungs were present throughout. Only internal
lower rungs remain. Every witness is simple:
each replacement has equally many internal
vertices, all new internal vertices were omitted,
and all joins are grid edges. Since every change
is in the upper two rows, both bottom corner
anchors survive. The lower cascade specified
below supplies the final $n-2$ additions.

We now give the additional endpoint templates
and higher-height completion.

First let $n,d$ be odd. On three rows, define a tail by appending
\[
 B_c,C_c,C_{c-1},B_{c-1}\quad(c=t,t-2,\ldots,4),
 \qquad\hbox{then }B_2.
\]
Call this list $T$; at $n=3$ it is just $B_2$. The full paths
\[
 F^- = C_0,B_0,A_0,A_1,\ldots,A_t,T,B_1,C_1,C_2,
 \qquad
 F^+ = C_0,C_1,B_1,B_0,A_0,A_1,\ldots,A_t,T,C_2
\]
have endpoints $C_0,C_2$, contain all $3n$ vertices and the complete
$A$ rail, and respectively avoid and use $C_0C_1$. Shortcut the first
$(d-1)/2$ ears $B_c,C_c,C_{c-1},B_{c-1}$ in decreasing $c$ order.
There are $(n-3)/2$ ears, enough because $d\le n-2$. They remove
disjoint bottom pairs at columns at least three, so neither endpoint
nor $C_0C_1$ is changed. Each resulting path has $3n-d+1$ vertices.
Reflect columns $j\mapsto t-j$ to obtain paths from $C_t$ to
$C_{t-2}$, respectively avoiding and using $e=C_{t-1}C_t$.
The full top rail survives.

For even $n,d$, delete $C_{t-1}$ from the baseline cycle $K$ and
orient its remaining path from $C_t$ to $C_{t-2}$. This path has
$3n-1$ vertices, avoids $e$ and retains $A_{t-1}A_t$. Shortcut the
first $(d-2)/2$ top ears
\[
 B_{c+1},A_{c+1},A_c,B_c\quad(c=0,2,\ldots,n-4)
\]
in increasing $c$ order, allowing reversal of a displayed traversal.
The deleted pairs are disjoint and exclude the far top pair.
For the use-$e$ path, start with
\[
 C_t,C_{t-1},B_{t-1},B_t,A_t,A_{t-1},\ldots,A_1,
 B_1,B_0,C_0,C_1,
\]
then append $C_c,B_c,B_{c+1},C_{c+1}$ for
$c=2,4,\ldots,n-4$. It omits only $A_0$, has the same endpoints
and uses $e$ and the far top edge. Shortcut its first $(d-2)/2$
displayed lower ears, in increasing $c$ order, by $C_cC_{c+1}$.
There are $(n-4)/2$ such ears, enough because $d\le n-2$.
Both shortened paths again have $3n-d+1$ vertices. At $n=4,d=2$
both shortening ranges are empty.

For an odd old height $R\ge3$, place these templates in its bottom
three rows and, if $R>3$, inflate their top far edge through
$Q(R-3,n)$. We obtain $X^-,X^+$ with endpoints $C_t,C_{t-2}$ and
orders $Rn-d+1$, respectively avoiding and using $e$. Also inflate
the initial three-row band cycle to obtain $Z$, of order $Rn-d$, retaining
the whole old bottom rail. All this geometry needs only the full
old host; it does not assume a particular inductive seed shape.

Suppose the anchored tree/order on the old $R$ rows is known. Append
rows $D,E$ and define the full new-row path
\[
 P=D_{t-1},D_{t-2},\ldots,D_0,E_0,E_1,\ldots,E_t,D_t.
\]
Replace $e$ in the old tree by $C_{t-1},P,C_t$. This subdivides a
tree edge through $2n$ new vertices, producing a spanning tree of
$(R+2)n-1$ edges. Every old witness contains $e$; replacing that
edge by the same seeded ear gives a simple cycle of order
$(R+2)n-d$ with the original unique missing edge. Execute the
entire old order. The old host is now full except $e$; the new
rows form $P$ and only interfaces $t-1,t$ are seeded.

Put
\[
 P'=D_{t-2},D_{t-3},\ldots,D_0,E_0,\ldots,E_t,D_t.
\]
It has $2n-1$ vertices. Join $X^-$ to $P'$ through interface $t$
and the proposed interface $t-2$, adding $C_{t-2}D_{t-2}$.
Use $X^+$ with the same joins to restore $e$. The lengths are
$(Rn-d+1)+(2n-1)=(R+2)n-d$; the avoid/use distinction supplies
the one-missing-edge condition. Next delete $C_{t-2}C_{t-1}$ from
$Z$ and join its complementary path to $P'$ followed by $D_{t-1}$,
through the known interfaces $t-2,t-1$. The sole missing edge is
$D_{t-1}D_t$. Its addition completes the $D/E$ perimeter.
For $j=t-3,t-4,\ldots,0$, remove $C_jC_{j+1}$ from $Z$ and
$D_jD_{j+1}$ from that perimeter, and join their complementary
paths through known interface $j+1$ and proposed interface $j$.
The two row sets are disjoint and the orders sum to
$Rn-d+2n$, so this fills every remaining $C/D$ interface. At
$n=3$ this descending range is empty.

Only internal $D/E$ rungs remain. The exact three-row band lower cascade on
$C,D,E$ is as follows. Put $q=0,\ldots,(n-d)/2-1$,
$k=2q+d-1$ and $s=k+1$. Its prefix from $C_k$ to $D_k$ is
\[
 C_k,C_{k-1},\ldots,C_0,D_0,
 \quad(E_{2p},E_{2p+1},D_{2p+1},D_{2p+2})_{p=0,\ldots,q-1},
 \quad D_{2q+1},D_{2q+2},\ldots,D_k.
\]
For $d=1$ the last range is empty because $D_{2q}$ is already
its endpoint. Join this prefix to the reversed Hamilton path of
the even-width baseline suffix in columns $s,\ldots,t$, obtained
by deleting its left upper rung. The cross joins use the full
$C,D$ rails. The resulting cycle has order
\[
 (6q+2d)+3(n-2q-d)=3n-d,
\]
omits $E_{2q},\ldots,E_{s-1}$ and has only rung $D_sE_s$ absent.
For $q=0$, after adding rung $d$, successively replace
$E_{c+1},D_{c+1},D_c$ by $E_{c+1},E_c,D_c$ for
$c=d-1,d-2,\ldots,1$, adding rung $c$ each time. For $q\ge1$
make only the first such switch $c=s-1$. The earlier iterations
provide every lower rung needed by the prefix ears. The final
suffix has width two; the total is $d+2((n-d)/2-1)=n-2$
additions. Every cycle retains $C_{t-1}C_t$, $E_{t-1}E_t$ and
$D_tE_t$: all omitted bottom vertices have columns at most
$t-2$, and the middle switches do not remove $D_t$.

Inflate each small cycle's top far edge through $Q(R-1,n)$ in
the full even-height upper old block. This inserts $(R-1)n$
disjoint vertices and gives order $(R+2)n-d$ without changing
its intended missing rung. All support edges of the inflation
are present. The two new bottom corner anchors were seeded in
$P$ and survive every phase. The completion contributes
\[
 1+1+1+(n-3)+(n-2)=2n-2
\]
additions, the exact increase in the host deficit from a tree.
Induction from height three proves the anchored odd-height band construction
at every odd height, in precisely the stated deficit domain.

\subsection{The both-even band }
\label{app:literal-c31}

Let $a,n\ge4$ be even and let $2\le d\le n-2$ be even. We first
complete a four-row edge state on $T,M,U,V$: the $T/M$ ladder is
full, the two $M/U$ end interfaces are present, and the lower
ladder contains the Hamilton path
\[
 Q=U_0,V_0,V_1,U_1,U_2,V_2,V_3,U_3,\ldots,U_t.
\]
All its rungs are present. For an absent lower horizontal at
an even cut $j$, shortcut $U_j,V_j,V_{j+1},U_{j+1}$;
at an odd cut, shortcut $V_j,U_j,U_{j+1},V_{j+1}$.
Each resulting lower path has $2n-2$ vertices and only the
proposed horizontal absent. Take the upper path $F_t$ on rows $T,M$, the Hamilton zigzag
from $M_0$ to $M_t$, and shortcut $(d-2)/2$ remote pairs
\[
 (T_0,T_1),(T_2,T_3),\ldots,(T_{d-4},T_{d-3}).
\]
It has $2n-d+2$ vertices and retains $T_{t-1}T_t$, since
$d\le n-2$. The known end interfaces join the paths into
a simple cycle of order $4n-d$. These $n-1$ additions make
the lower ladder full.

For each internal interface $j$, keep the upper $F_j$ (odd $j$)
or $E_j$ (even $j$) unchanged. Its suffix contains the top far
edge, including $j=n-2$. Shorten the lower $F_j$ by $d/2$
pairs, or the lower $E_j$ by $(d-2)/2$ pairs, using the exact
prefix-then-peel convention above. For odd internal $j\le n-3$
the capacity is at least $n/2>d/2$; for even internal
$j\le n-2$ it is at least $n/2-1>(d-2)/2$. Thus the orders
are respectively $2n+(2n-d)$ and $(2n-1)+(2n-d+1)$.
Join through interface zero and proposed interface $j$.
Both ladders are full, so the proposed interface is the sole
missing edge. These $n-2$ additions finish the four-row state,
and every completion witness retains the top far edge.

To obtain its tree base, take the three-row band seed and its first $n$
upper additions on three rows of width $n$ and deficit $d$.
Replace its whole bottom rail by the displayed $Q$, in the
seed and every upper witness. The replacement loses $n-1$
edges, gains $2n-1$ edges and introduces $n$ vertices, so the
seed is a spanning tree of $4n-1$ edges and every witness has
order $4n-d$. After these additions the exact four-row state
just described holds. The completion makes $n+(n-1)+(n-2)$
$=3n-3$ additions, accounting for every missing edge.

For any higher even $a\ge6$, put $R=a-3$, an odd integer.
Use the anchored odd-height band construction on the old $R$ rows. Append
three rows $D,E,F$. Reflect the baseline three-row cycle $K$
vertically to obtain $J$ on these rows: it has the complete
$D$ rail, the lower $E/F$ zigzag, all lower rungs and only
the $D/E$ end interfaces. Delete its far $D$ edge to obtain
the full $3n$-vertex path $P$ from $D_{t-1}$ to $D_t$, starting
$D_{t-1},D_{t-2}$. Subdivide the old anchored edge
$e=C_{t-1}C_t$ by $C_{t-1},P,C_t$ in the old tree and every
old witness. The new seed is a spanning tree of $an-1$ edges,
and all old witnesses have order $an-d$ with their original
unique missing edges.

After the old order, let $P'$ omit only the first vertex of
$P$. The odd-height band endpoint paths $X^-,X^+$ have order $Rn-d+1$;
joining each to the $3n-1$-vertex $P'$ adds interface $t-2$
and then restores $e$, exactly as in the two-row graft.
The old odd-height band cycle $Z$ retains its full bottom rail. Removing
$C_{t-2}C_{t-1}$ and joining its complement to $P'$ followed
by $D_{t-1}$ restores the missing far $D$ horizontal, making
$J$ present. Complementary paths of $Z$ and $J$ then add
interfaces $j=t-3,\ldots,0$ using known interface $j+1$.
All lengths are $Rn-d+3n=an-d$.

The residual state on $C,D,E,F$ is exactly the four-row state
proved above. Each completion witness retains its top far
edge in row $C$. Inflate that edge through $Q(R-1,n)$ in
the already full upper old rows, gaining $(R-1)n$ disjoint
vertices. The resulting order is $(4n-d)+(R-1)n=an-d$;
the intended new edge is still its only missing edge. This
finishes the host. This direct graft does not assert or use
a common bottom anchor for the resulting even-height order.
Its new completion adds
$2+1+(n-3)+(n-1)+(n-2)=3n-3$ edges, exactly
the increase in the host deficit caused by its three new rows.
At $n=4$ only $d=2$ occurs and all zero shortening ranges
are interpreted as no operations.

\subsection{The even-height, odd-width band }
\label{app:literal-c40}

Let $n\ge3$ be odd and let $2\le d\le n-1$ be even.
We construct anchored trees at every even height at least four,
with both bottom far horizontal and right lower end rung in
every witness. For $d=2$, the four-row tree base is the
transpose of odd-height band on odd height $n$, width four and deficit two.
The two corner anchors transpose to exactly the required anchors.
This includes $n=3$, its only deficit.

For $d\ge4$, put $\delta=d-1$. Use the three-row band tree and first $n$
upper additions on $T,M,U$ with deficit $\delta$. Replace
the entire $U$ rail by $E_t$ on rows $U,V$:
\[
 Q=U_0,U_1,V_1,V_2,U_2,U_3,V_3,V_4,U_4,\ldots,U_t,
\]
omitting $V_0$, and attach $V_0$ by the seed edge $V_0V_1$.
The replacement loses $n-1$ edges, gains $2n-2$ and adds
one leaf edge, giving a tree of $4n-1$ edges. Every upper
witness gains $n-1$ vertices, so its order becomes $4n-d$;
both lower corner anchors are retained. The upper ladder
is now full, $Q$ and $V_0V_1$ are present, and the $M/U$
end interfaces are known.

Add $U_0V_0$ by replacing the initial segment
$U_0,U_1,V_1$ of $Q$ by $U_0,V_0,V_1$.
Join that $2n-1$-vertex lower path to the upper $E_t$
shortened by $(d-2)/2$ remote ears at pairs
$(T_1,T_2),(T_3,T_4),\ldots$; its order is $2n-d+1$.
All chosen pairs precede the far pair because $d\le n-1$.
The lower anchors survive. Of the missing horizontals in
the lower ladder, reserve $U_{t-1}U_t$. For each other
missing $U$ horizontal at an odd cut $j$, shortcut
$U_j,V_j,V_{j+1},U_{j+1}$; for a missing $V$
horizontal at an even cut $j\ge2$, shortcut
$V_j,U_j,U_{j+1},V_{j+1}$ in the original $Q$.
Join the resulting $2n-3$-vertex path to upper
$E_t$ shortened by $(d-4)/2$ pairs. The upper order is
$2n-d+3$, hence the cycle has order $4n-d$. Each such
shortcut avoids $V_{t-1},V_t,U_t$, preserving both anchors.
There are $n-3$ such additions, which may be taken in any order:
each witness uses the original $Q$ and the already full upper ladder.

Add middle interface $t-1$ using the full lower path
\[
 U_t,V_t,V_{t-1},\ldots,V_0,U_0,U_1,\ldots,U_{t-1},
\]
which is the reflected $F_1$ and avoids the reserved far
$U$ edge. In the upper ladder use its corresponding full
perimeter path $M_t,T_t,T_{t-1},\ldots,T_0,
M_0,M_1,\ldots,M_{t-1}$, peeling $d/2$
whole columns successively from its left end. Precisely,
for $c=0,1,\ldots,d/2-1$, replace
$T_{c+1},T_c,M_c,M_{c+1}$ by $T_{c+1},M_{c+1}$.
Its order
is $2n-d$; its endpoints survive because
$d/2\le(n-1)/2<n-1$. The known interface $t$ and proposed
interface $t-1$ join the two paths into the required cycle.
Now add the reserved horizontal using full lower $F_{t-1}$,
whose far suffix contains that horizontal and both anchors,
and upper $F_{t-1}$ shortened by $d/2$ pairs. The joins
at zero and $t-1$ are known. The lower ladder is full.

For every other internal interface $j$, keep the lower
$F_j$ or $E_j$ unchanged and shorten the upper path by
$d/2$ or $(d-2)/2$ pairs, respectively. For odd internal
$j\le n-2$, F capacity is at least $(n-1)/2$; for even
internal $j\le n-3$, E capacity is at least $(n-1)/2$.
The target shortenings therefore exist. The order sums
are $2n+(2n-d)$ and $(2n-1)+(2n-d+1)$. The unchanged
lower suffix retains both corner anchors. There are
$n-3$ such additions. The four-row base thus makes
\[
 n+1+(n-3)+1+1+(n-3)=3n-3
\]
additions and fills every missing edge.

\paragraph{Protected-top completion.}
Consider four consecutive rows $A,B,D,E$ with the full
$A/B$ ladder, all $B/D$ interfaces and the $D/E$ perimeter.
All internal $D/E$ rungs can be added under $C_{4n-d}$
with the top far edge and both lower corner anchors retained.
First add rung one using the cyclic list
\[
 D_1,D_0,\ E_d\text{ in }A/B\text{ from }B_0\text{ to }B_d,
 \ D_d,D_{d+1},\ldots,D_t,E_t,E_{t-1},\ldots,E_1.
\]
Its upper part has $3n-d+1$ vertices and its $E$ part
$n-1$. It omits $A_0$, $D_2,\ldots,D_{d-1}$ and $E_0$,
retains all three far edges, and only rung one is absent.

For $j=2,\ldots,t-1$ split the $E$ rail at cut $j-1/j$.
Use proposed rung $j$, previous rung $j-1$, and the short
$D_{j-1}D_j$ edge. A disjoint long path from $D_0$ to
$D_t$ is specified next. If $d<t$, put
\[
 p=\min(j-2,t-d-1),\qquad q=p+d+1.
\]
Then $0\le p\le j-2$, $j+1\le q\le t$, and $q-p$ is
odd. The full $A/B$ path from $B_p$ to $B_q$ starts
\[
 B_p,B_{p-1},\ldots,B_0,A_0,A_1,\ldots,A_p,
\]
then appends $A_{c+1},B_{c+1},B_{c+2},A_{c+2}$ for
$c=p,p+2,\ldots,q-3$, and finally
\[
 A_q,A_{q+1},\ldots,A_t,B_t,B_{t-1},\ldots,B_q.
\]
These lists partition the ladder. If $p=0$, shortcut
$B_0,A_0,A_1,B_1$; if $p\ge1$, shortcut
$B_1,B_0,A_0,A_1$. The resulting $Y$ has $2n-2$ vertices
and the same endpoints. For $p=0$, $q=d+1\le t-1$,
so the far top pair is not deleted; for $p\ge1$ only
column-zero vertices are deleted. The long path is
\[
 D_0,D_1,\ldots,D_p,Y,D_q,D_{q+1},\ldots,D_t.
\]
It has $3n-d-2$ vertices. Its $D$-row gap contains
$D_{j-1},D_j$, so the short pair is disjoint. The cycle
is the long path followed by
\[
 E_t,E_{t-1},\ldots,E_j,D_j,D_{j-1},
 E_{j-1},E_{j-2},\ldots,E_0.
\]
Its order is $(3n-d-2)+2+n=4n-d$, and only rung $j$
is absent.

If $d=t$ and $n\ge5$, use instead $Y=E_t$ in the
$A/B$ ladder, shortcutting $B_1,A_1,A_2,B_2$ to
$B_1,B_2$. Its order is $2n-3$, and the far top
edge survives. The long path $D_0,Y,D_t$ has
$2n-1$ vertices. With the same short pair and $E$
pieces the cycle has order $(2n-1)+2+n=3n+1=4n-d$.
For $n=3$ the range $j\ge2$ is empty, so this special
deletion is never used. In all cases the $E$-rail
split lies left of its far edge and $D_tE_t$ remains;
thus both lower anchors survive. This proves the
protected-top completion with $n-2$ ordered additions.

\paragraph{Even-height endpoint templates.}
On four rows $A,B,C,D$, define $Z$ from $C_0$ to
$C_t$ by appending blocks
\[
 C_c,B_c,A_c,A_{c+1},B_{c+1},C_{c+1}
 \quad(c=0,2,\ldots,n-5),
\]
then the last-three-column tail
\[
 C_{t-2},B_{t-2},A_{t-2},A_{t-1},A_t,
 B_t,B_{t-1},C_{t-1},C_t.
\]
The empty block range at $n=3$ leaves exactly that
tail. Join $Z$ to $D_t,D_{t-1},\ldots,D_0$ to
obtain a Hamilton cycle $K_4$, containing the full
$D$ rail and the top far edge. Its prefix remote
ears have pairs $(A_0,A_1),(A_2,A_3),\ldots,
(A_{n-5},A_{n-4})$.
Delete $D_{t-1}$ from $K_4$ and orient the remaining
path from $D_t$ to $D_{t-2}$. Shortcut its first
$(d-2)/2$ prefix remote ears. The number of available
ears is $(n-3)/2$, at least $(d-2)/2$ because
$d\le n-1$. The result $X^-_4$
has order $4n-d+1$, avoids the bottom far edge
and retains the top far edge.

For $X^+_4$, begin $D_t,D_{t-1},C_{t-1},C_t$,
follow $E_t$ in the $A/B$ ladder in reverse from
$B_t$ to $B_0$, then take the full $C/D$ path in
columns zero through $t-2$: append blocks
$C_c,D_c,D_{c+1},C_{c+1}$ for
$c=0,2,\ldots,n-5$, then $C_{t-2},D_{t-2}$.
Its three disjoint pieces have orders
$4$, $2n-1$ and $2n-4$, respectively. Thus it has
order $4n-1$, omits $A_0$ and contains
the bottom far edge. Shortcut its first $(d-2)/2$
upper remote ears at starts $1,3,\ldots,d-3$.
The resulting order is $4n-d+1$; none of these
pairs meets the far top pair.

For a same-deficit cycle $H_4$, shorten $K_4$ by
$d/2$ prefix remote ears when $d\le n-3$;
the capacity inequality is $d/2\le(n-3)/2$. At
the maximum $d=n-1$, shorten all $(n-3)/2$ such
ears and also replace
\[
 B_t,B_{t-1},C_{t-1},C_t\quad\hbox{by}\quad B_t,C_t.
\]
The extra removed pair is disjoint from the remote
deletions. Thus $H_4$ has order $4n-d$, retains
the complete $D$ rail and the far top edge. At
$n=3,d=2$ only this last tail shortcut is used.

For even old height $R\ge4$, place the templates
in its bottom four rows and inflate their top
far edge through $Q(R-4,n)$ if $R>4$; at $R=4$
make no inflation. We obtain $X^-,X^+$ of order
$Rn-d+1$, respectively avoiding and using the
bottom far edge $e$, and a cycle $H$ of order
$Rn-d$ containing the complete bottom rail.

\paragraph{Anchored two-row graft.}
Assume the anchored construction on even old
height $R$, append rows $D,E$, and subdivide
$e=C_{t-1}C_t$ in its tree and every witness by
\[
 C_{t-1},D_{t-1},D_{t-2},\ldots,D_0,
 E_0,E_1,\ldots,E_t,D_t,C_t.
\]
The seed is a tree of $(R+2)n-1$ edges, and the
old witnesses gain $2n$ disjoint vertices. Execute
the whole old order. The old host is full except
$e$, and only the new perimeter path and its
interfaces at $t-1,t$ have been seeded. Put
\[
 P'=D_{t-2},D_{t-3},\ldots,D_0,
 E_0,E_1,\ldots,E_t,D_t.
\]
This has $2n-1$ vertices and omits only $D_{t-1}$.
Join $X^-$ to $P'$ through known interface $t$
and proposed interface $t-2$, then use $X^+$
with the same joins to restore $e$. The lengths
are $(Rn-d+1)+(2n-1)=(R+2)n-d$.
Delete $C_{t-2}C_{t-1}$ from $H$, orient its
complementary path from $C_{t-1}$ to $C_{t-2}$,
and join it to $P'$ followed by $D_{t-1}$ through
the known interfaces $t-2,t-1$. This is a cycle
of order $Rn-d+2n$ with only $D_{t-1}D_t$
absent. Restoring that edge makes the entire
$D/E$ perimeter present. For
$j=t-3,t-4,\ldots,0$, delete $C_jC_{j+1}$ from
$H$ and $D_jD_{j+1}$ from the present perimeter,
and join their complementary paths through known
interface $j+1$ and proposed interface $j$.
Their orders sum to $(R+2)n-d$, and only the
proposed interface is absent. The two row sets
are disjoint; the complete $E$ rail and right
end rung survive, preserving both new bottom
anchors. At $n=3$ this interface range is empty.

Apply the protected-top four-row completion to
the last two old rows and $D,E$. Its top far
edge is in row $R-2$; inflate it through the
full upper block of even height $R-2$. The
order becomes $(4n-d)+(R-2)n=(R+2)n-d$ and
the intended rung remains the sole missing
edge. The lower anchors are unchanged. The
completion adds $1+1+1+(n-3)+(n-2)=2n-2$
edges, the exact increase in the host deficit
from a tree. This proves the anchored even-height, odd-width band
construction at every even height at least
four, including its maximum deficit and
smallest width.

\end{document}